\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{pine}{HTML}{075F58}
\definecolor{slate}{HTML}{354D61}
\hypersetup{colorlinks=true,linkcolor=pine,citecolor=pine,urlcolor=pine,
  pdftitle={Exact first returns of prefixes in normal digit sequences},
  pdfsubject={Research preprint, PrefixReturns Project},
  pdfauthor={wdlpiaoyi}}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\ev}{E_{\mathrm{ev}}}
\newcommand{\HD}{\dim_{\mathrm H}}
\newcommand{\PD}{\dim_{\mathrm P}}
\newcommand{\LB}{\underline{\dim}_{\mathrm B}}
\newcommand{\UB}{\overline{\dim}_{\mathrm B}}
\newcommand{\dims}{\operatorname{Dim}}
\newcommand{\val}{\operatorname{val}_B}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\tree}{\mathcal T}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\small\color{pine}PrefixReturns Project \quad / \quad Research preprint\par}
\vspace{7pt}
{\LARGE\bfseries Exact first returns of prefixes\\[3pt] in normal digit sequences\par}
\vspace{7pt}
{\large wdlpiaoyi\par}
\vspace{3pt}
{\small \href{https://orcid.org/0009-0007-8405-4127}{ORCID: 0009-0007-8405-4127}
\quad \href{https://github.com/wdlpiaoyi/PrefixReturns/issues}{Contact and corrections: GitHub Issues}\par}
\vspace{4pt}
{\small\color{slate}Based on the GitHub release v0.1.0 (2 January 2027). No independent human peer review.}
\end{center}

\begin{abstract}
For each consecutive group of prefix lengths we prescribe the first positive
shift at which each prefix reappears. Successive destination blocks must leave
at least one digit between them, but each block may overlap its source.
Every such schedule has a binary realization. For normal realizations in any
integer base, a necessary and sufficient condition is zero density of the
recursive copies of position zero. This condition yields a product test for
whole periods and an exact dyadic series test for the existence of a feasible
schedule under a prescribed gap bound. On the real line the Hausdorff and
packing dimensions of the nonempty normal sets are the lower and upper
asymptotic proportions of positions outside the destination blocks.
Every pair in the closed triangle \(0\le h\le p\le1\) occurs, including the
edge \(h=0\). We give proofs, describe the scope of the Lean formalization,
and examine a short-marker assertion in an earlier insertion argument.
\end{abstract}

\section{The problem and the results}\label{sec:results}

Suppose a decimal expansion begins with \(\mathtt{141592}\). Can it be
normal if we prescribe the first return of every longer prefix?
Require the prefixes of lengths \(7\) and \(8\) to return for the first
time at shift \(64=8^2\), those of lengths \(9\) and \(10\) at
\(100=10^2\), and those of lengths \(11\) and \(12\) at \(144=12^2\).
Continue in pairs, using the squares of consecutive even integers.
The answer is yes. The set of normal continuations has Hausdorff and
packing dimensions \(3/4\). Corollary~\ref{cor:square} treats any
prescribed initial word in any integer base.

\subsection{Conventions}

Let \(B\ge2\) be an integer and \(\A=\{0,\ldots,B-1\}\).
Write \(\N=\{0,1,\ldots\}\). Digits, shifts and schedule rows start at zero.
Intervals of digit positions are half open. For \(x\in\A^{\N}\) write
\(P_k=x[0,k)\) and, for \(m\ge1\), put
\[
 R_m(x)=\min\{t\ge1:x[t,t+m)=P_m\},\qquad \min\varnothing=+\infty.
\]
The shift \(t\) may be smaller than \(m\). For a word \(w\) of length \(r>0\),
let \(A_w(P_k)\) count all starts \(j\ge0\) with \(j+r\le k\) and
\(x[j,j+r)=w\), including overlaps. A stream is \emph{normal} if
\(A_w(P_k)/k\to B^{-r}\) for every such word.

A \emph{strict schedule} consists of positive integers \(n_i,\ell_i\)
for \(i\in\N\) with
\begin{equation}\label{eq:strict}
 n_{i+1}>n_i,\qquad e_i=\ell_i+n_i,\qquad
 d_i=\ell_{i+1}-e_i\ge1.
\end{equation}
Put \(n_{-1}=0\) for indexing only. Starting at a fixed row \(I\), require
\begin{equation}\label{eq:exact}
 R_m(x)=\ell_i\qquad(i\ge I,\quad n_{i-1}<m\le n_i).
\end{equation}
Write \(E_I\) for the set of real values
\[
 \val(x)=\sup_{k\ge0}\sum_{j<k}x_j B^{-j-1}\in[0,1]
\]
of normal streams satisfying \eqref{eq:exact}. Put
\(\ev=\bigcup_{I\ge0}E_I\). In particular \(E_0\) imposes all rows.
Eventual enforcement allows the starting row to depend on the stream.
We work with images of sets of streams throughout.

The \emph{destination} of row \(i\) is \([\ell_i,e_i)\).
The copy equations read \(x_{\ell_i+j}=x_j\) for \(0\le j<n_i\).
They follow from \eqref{eq:exact} for \(i\ge I\) by taking \(m=n_i\).
They ensure a match at the prescribed shift. To prove firstness one
must also exclude every earlier positive shift.

\subsection{Two counts}

Let \(b_i(k)=\min\{n_i,(k-\ell_i)_+\}\) and \(S_i=\sum_{j<i}n_j\).
Define the number of directly copied positions \(C\) and the recursive
count \(Q\) by
\begin{equation}\label{eq:counts}
 C(k)=\sum_i b_i(k),\qquad Q(0)=0,\qquad
 Q(k)=1+\sum_{i:\,b_i(k)>0} Q(b_i(k))\quad(k>0).
\end{equation}
Only finitely many terms occur, and each argument on the right is smaller
than \(k\). Equivalently, place one mark at position zero, copy marks
along with digits, and leave every other position outside destinations
unmarked. The marks record ancestry, regardless of accidental equalities
between digits. Each visible destination contributes the marks on a prefix
of length \(b_i(k)\), giving \eqref{eq:counts} even during self-overlap.

The number of positions available before enforcing firstness is
\(f(k)=k-C(k)\). Put
\begin{align}
 \rho&=\limsup_{k\to\infty} C(k)/k
      =\limsup_{i\to\infty} S_{i+1}/e_i,\label{eq:rho}\\
 \sigma&=\liminf_{k\to\infty} C(k)/k
      =\liminf_{i\to\infty} S_i/\ell_i.\label{eq:sigma}
\end{align}
Indeed, on \([\ell_i,\ell_{i+1}]\) we have
\(C(k)=S_i+\min(n_i,k-\ell_i)\).
During copying the ratio equals \(1-(\ell_i-S_i)/k\) and increases
weakly. In the gap it equals \(S_{i+1}/k\) and decreases weakly.
Thus the maximum is at \(e_i\), and the minimum is at one of the two
ends of the stage. In particular \(0\le\sigma\le\rho\le1\).

\subsection{Statements}

\begin{mainthm}[Firstness and normality]\label{thm:normal}
Every strict schedule admits a binary stream satisfying all rows.
For each \(B\ge2\) and every fixed \(I\), the following conditions are equivalent.
\begin{enumerate}
\item \(E_0\ne\varnothing\).
\item \(E_I\ne\varnothing\).
\item \(\ev\ne\varnothing\).
\item Some normal stream obeys the copy equations from some row onward.
\item \(Q(k)=o(k)\).
\end{enumerate}
The last condition holds whenever \(\rho<1\).
If it holds, any prescribed word of length \(s\) is possible in \(E_I\)
provided \(s\le n_{I-1}\) and \(2s\le\ell_I\). In particular \(I=2s\)
works for every word of length \(s\).
\end{mainthm}

\begin{mainthm}[Whole periods]\label{thm:period}
Every strict schedule with a normal solution satisfies
\begin{equation}\label{eq:prod}
 \lim_{i\to\infty}\prod_{j<i}\frac{e_j}{\ell_{j+1}}=0 .
\end{equation}
If \(\ell_i\mid n_i\) for every sufficiently large \(i\), this condition
is also sufficient. When \(n_i=m_i\ell_i\) on all rows,
\(Q(\ell_i)=\prod_{j<i}(1+m_j)\).
\end{mainthm}

\begin{mainthm}[A bound on the gaps]\label{thm:cap}
Let \(F:\N\to\N\) be nondecreasing and positive on positive integers.
For every \(B\ge2\) there exists a strict schedule with
\(d_i\le F(n_i)\) for all \(i\) and a normal realization of all rows
if and only if
\begin{equation}\label{eq:series}
 \sum_{j=1}^\infty \frac{F(2^j)}{2^j}=+\infty .
\end{equation}
The equivalence persists if the stream is required only to be normal
and to obey the copy equations eventually. The schedule is existential
in both statements.
\end{mainthm}

We use the Euclidean metric. For \(S\subseteq[0,1]\), write \(N_k(S)\)
for the least number of sets of diameter at most \(B^{-k}\) covering \(S\).
Define \(\LB S,\UB S\) by taking the lower and upper limits of
\(k^{-1}\log_B N_k(S)\) for nonempty \(S\), with both dimensions zero
for the empty set. We use the modified upper box formula for packing
dimension,
\begin{equation}\label{eq:pack}
 \PD S=\inf_{S=\bigcup_{j\ge0} S_j}\ \sup_{j\ge0}\UB S_j.
\end{equation}
No regularity of the pieces is imposed. Write
\(\dims S=(\HD S,\PD S,\LB S,\UB S)\), with \(\HD\) the Hausdorff
dimension. Section~\ref{sec:geometry} explains the conventions and the
boundary of the formalization.

\begin{mainthm}[Real dimensions and their joint range]\label{thm:geometry}
Suppose \(Q(k)=o(k)\). Set \(h=1-\rho\) and \(p=1-\sigma\). Then
\[
\begin{array}{ll}
 \dims E_I=(h,p,h,p)&\text{for every fixed } I,\\
 \dims \ev=(h,p,1,1),&\\
 \dims(\ev\cap(a,b))=(h,p,1,1)&\text{for }0\le a<b\le1 .
\end{array}
\]
All these sets are nonempty. The fixed-row formula also holds after
prescribing a word under the two size conditions of Theorem~\ref{thm:normal}.
For every pair of real numbers \(0\le h\le p\le1\), a single strict
schedule with \(Q(k)=o(k)\) realizes the displayed formulas simultaneously
for all integer bases \(B\ge2\). Conversely every pair obtained from a
nonempty \(E_I\) lies in this triangle.
\end{mainthm}

It is the schedule that can be shared across bases. The streams realizing
it may depend on the base. The spectrum here varies the schedule and
records two dimensions of each solution set.

\section{Earlier exact schedules}\label{sec:prior}

The prescription of exact prefix returns has several direct precedents.
We compare their auxiliary lemmas since a theorem about limiting return
rates can conceal a stronger intermediate result. For this comparison write
\(R'_m=\min\{t\ge m:x[t,t+m)=P_m\}\). The following full-dimension
statements concern the symbolic metric in which a common prefix of length
\(k\) and a mismatch at the next digit give distance \(B^{-k}\).

\paragraph{Feng and Wu.}
Lemma 1 of \cite[p.~82]{FW} prescribes \(R'_m=\ell_m\) for all sufficiently
large individual lengths, assuming eventually
\(\ell_{m+1}\ge\ell_m+2m\) and \(\ell_m/m^2\to\infty\).
The resulting set has Hausdorff dimension one. Saussol and Wu
\cite[Definition 3 and Lemma 4]{SW} use positive shifts and an insertion
construction with a marker outside the input alphabet and two distinct
non-marker symbols.

\paragraph{Peng.}
In \cite[Lemma 2, p.~131]{Peng} the return time counts a one-based start
\(t>m\), so it equals \(R'_m+1\). The lemma prescribes that start as \(l_j\)
for the group \(k_j\le m<k_{j+1}\) eventually, with full Hausdorff
dimension. For \(j\ge2\) put \(n_j=k_{j+1}-1,\ \ell_j=l_j-1\).
We use strict increase, explicit in the French statement
\cite[Lemme 0.2, p.~130]{Peng}. Reindex the positive-length tail
from zero. Adding shorter lengths to the first row has no effect
on an eventual requirement. The hypotheses give gaps of at least
four, \(\ell_j\ge n_j+1\) and \(\sum_{t=2}^j n_t=o(\ell_j)\).
For these positive lengths, adding one per summand preserves the
last condition in both directions. If one separately allows empty
groups, deleting them can only enlarge gaps. For infinitely many
retained groups the original cumulative bound implies the bound
along the retained rows. No converse under deletion is needed.
Finitely many nonempty groups give a vacuous eventual requirement.
Appendix~\ref{app:peng} isolates a problem with the proof's description of
marker positions. The distinction between a short marker and a full
prefix is important for firstness.

\paragraph{Kim and Li.}
Lemma 2.2 in \cite[p.~6 of the preprint]{KL} uses exactly the
overlap-permitting \(R_m\). It gives full Hausdorff dimension for
eventually prescribed groups with \(d_i\ge3\) and
\(i(n_i+3)/\ell_i\to0\) in their one-based indexing.
Thus the prescribed copies eventually start beyond their sources,
and monotonicity of \(n_i\) gives negligible cumulative copying.
All three full-dimension comparisons have \(\rho=0\) on their respective
schedules. In the first case use \(\sum_{r\le m} r=O(m^2)\).
For the non-overlap conventions, a realization of the positive-shift
requirements also realizes the non-overlap requirements once
\(\ell_i\ge n_i\).

\paragraph{Why the earlier non-overlap conclusions suffice here.}
In the other direction, suppose \(R'_s>s\) for every \(s\ge M\ge1\).
If a prefix of length \(m\ge3M\) recurred at \(0<t<m\), the first
\(m+t\) letters would have period \(t\). Put \(s=t\lceil M/t\rceil\).
For \(t\ge M\) we have \(s=t\), and for \(t<M\) we have \(s<M+t\).
In both cases \(2s\le m+t\), so the first two blocks of length \(s\)
are equal. This gives \(R'_s=s\), a contradiction. Thus \(R_m=R'_m\)
for every \(m\ge3M\). Both the Feng--Wu and the Peng prescriptions
satisfy the strict inequality eventually. Their lemmas already imply
the corresponding eventual positive-shift statements. This argument
can change the first enforced row. Strict inequality matters, as is
seen on a constant sequence.

\paragraph{Related encodings and dimension formulas.}
In the open/closed prefix sequence of \cite[Definition 7 and Remark 8]{DLFZ},
the \((m+1)\)-st closed prefix, when it exists, ends at length \(m+R_m\).
Thus an exact schedule also specifies a familiar prefix statistic.
For binary digit restrictions with all other digits fixed to zero,
\cite[eqs.~(4)--(8) and Lemma 3]{WWW} relates Hausdorff and lower
box dimension to the lower density of the free positions, and packing
and upper box dimension to their upper density. Here a destination
digit is determined by an earlier digit. The lower bound must retain
the same asymptotic freedom in the presence of recursive equalities,
firstness and all the normality constraints.

\paragraph{Normality changes the lower-bound problem.}
Full Hausdorff dimension alone gives no lower bound on intersection with
the normal set. For instance, in the fixed-\(q\) seed family of Kim and Li
(their \(F_q\), with the parameter renamed), regularly placed ones prevent
\(0^q\) after the initial block. In a prefix of length \(k\) whose last
insertion starts in row \(i\), the inserted length is at most
\(i(n_i+3)=o(k)\). Every additional \(0^q\) window must meet an inserted
digit, so its frequency is zero for each fixed \(q\). Taking a supremum
of dimension bounds over \(q\) does not furnish normal streams.
We will allow the two guard words to change with the prefix, and control
their copies at every depth. These comparisons are selective. We make
no priority claim.

\paragraph{A related normality criterion.}
Reda \cite{Reda} gives a sufficient condition for a binary stream to be
normal. For all but finitely many finite words, the letters following
the first and second occurrences of the word must differ. This criterion
concerns arbitrary words. Here we prescribe the first return times of
prefixes. Our proofs do not use Reda's result.

\section{Forcing the first match}\label{sec:encode}

We give two ways to fill a gap. The first alone proves the binary
assertion. The second lets us read a separate input stream in
preassigned positions. We use it even when the proportion of copies
approaches one.

\subsection{Initialization and the local condition}

For the moment start at row zero. Fix an input stream \(z\), and prescribe
an initial word of length \(s\le n_0\), with \(2s\le\ell_0\).
We seek the first row only for \(s<m\le n_0\), and the later rows in full.
Keep the prescribed digits. When \(s=0\) set \(x_0=0\).
Fill the remaining positive positions before \(\ell_0\) with the same
digit different from \(x_0\). No \(0<t<\ell_0\) can start a match of
length \(m>s\). Indeed, \(t\ge s\) fails on the first symbol. If
\(0<t<s\), a match propagates \(x_0\) along the multiples of \(t\)
until the first multiple at least \(s\). Its predecessor is below \(s\),
so the propagation is valid, and that multiple lies in \([s,2s)\),
a contradiction.

At row \(i\) abbreviate \(a=\ell_i,\ N=n_i,\ d=d_i,\ e=a+N\).
Write \(x_{a+j}=x_j\) successively for \(0\le j<N\). Every read is
from an earlier position, including when \(N>a\).
By the end of this operation \(W=P_{N+1}\) is known since \(N<e\).
It suffices to achieve
\begin{equation}\label{eq:step}
 x[t,t+N+1)\ne W\qquad(a\le t<e+d).
\end{equation}
In proving this, the next destination begins with \(P_N\) since
\(n_{i+1}>N\). This use of the next copy imposes no look-ahead in writing
the gap. For any required \(m\) in row \(i\), a putative earlier start
falls in the initial region or in a row \(j<i\) where a match of length
\(m\) would imply a match of length \(n_j+1\). This proves firstness once
\eqref{eq:step} holds at every row.

\begin{lemma}[Pure filling]\label{lem:pure}
If each digit of the gap avoids \(c=x_N\), then \eqref{eq:step} holds.
\end{lemma}
\begin{proof}
The last digit of a candidate window is at or beyond \(e\).
If it is in the gap, it differs from \(c\). Otherwise the window
consists of a suffix of the current copy of length \(b\), a nonempty
suffix of the gap of length \(u\), and the first \(r\) letters of the next
copy. Here \(b=0\) is possible, \(b+u+r=N+1\), and \(r\le N-b\).
Write \(D(j)\) for the number of \(c\)'s in \(P_j\).
A match would identify \(x[N-b,N)\) with \(P_b\), giving
\(D(N)=D(N-b)+D(b)\). The whole window would then give
\[
 D(N+1)=D(b)+D(r)\le D(b)+D(N-b)=D(N),
\]
contrary to \(x_N=c\).
\end{proof}

For every alphabet we can use digit \(1\) when \(c=0\) and \(0\)
otherwise. With \(s=0\) and pure filling everywhere we obtain the
binary realization in Theorem~\ref{thm:normal}.

\subsection{Admitting input digits}

Set \(L=L(N)=\floor{\log_2 N}+4\) and \(T=\floor{N/2}\).
We have \(2^L\ge8(N+1)\). Use the guarded construction precisely when
\begin{equation}\label{eq:eligible}
 e_0<N,\qquad L\le T,\qquad 2L+T\le N+1,\qquad 2L\le d .
\end{equation}
Otherwise use pure filling. The first three tests hold eventually,
and the first row uses pure filling. When \(e_0<N\), the two digits
\(x_{n_0}\) and \(x_{e_0}\) both occur in \(P_N\) and differ. Consequently
\(P_N\) is nonconstant whenever guards are needed.

\begin{lemma}[Two binary guards]\label{lem:guards}
Under \eqref{eq:eligible} there exist \(U,V\in\{0,1\}^L\), each absent
as a factor of \(W\), satisfying the following implications for every
\(1\le j\le L\).
\begin{align*}
 x[j-1,N)=P_{N+1-j}\quad&\Longrightarrow\quad
 U[0,j)\ne W[N+1-j,N+1),\\
 W[j,N+1)=P_{N+1-j}\quad&\Longrightarrow\quad
 V[L-j,L)\ne P_j .
\end{align*}
\end{lemma}
\begin{proof}
For each choice, the factors of \(W\) exclude at most \(N+1\) candidates,
a fraction at most \(1/8\). Fixing \(j\) symbols excludes a fraction at
most \(2^{-j}\), even if \(W\) has digits outside \(\{0,1\}\).
For \(U\), the premise with \(j=2\) would make \(P_N\) constant.
The remaining exclusions cost at most
\(1/2+\sum_{j\ge3}2^{-j}=3/4\).
For \(V\), the premise with \(j=1\) would make \(W\) constant.
The remaining cost is at most \(\sum_{j\ge2}2^{-j}=1/2\).
Each total is less than one.
\end{proof}

Fix a choice for each possible \(W\). In a guarded gap write
\begin{equation}\label{eq:layout}
 U z_1\, U z_2\,\cdots\, U z_q\, V,\qquad
 q\ge1,\quad 0\le |z_j|\le T ,
\end{equation}
where the \(z_j\) are consecutive unused pieces of the same stream \(z\).
Continue reading \(z\) across successive gaps. The following rules determine
the lengths from the schedule alone. At residual gap length \(D\ge2L\),
\begin{itemize}
\item If \(D\le2L+T\), finish with \(U\), then \(D-2L\) input digits,
then \(V\).
\item If \(D\ge3L+T\), put \(U\) and \(T\) input digits, then repeat
with \(D-L-T\).
\item In the remaining case finish with \(U\), then \(D-3L\) input
digits, then \(UV\).
\end{itemize}
Here \(T\ge L\) makes the last instruction valid. In particular the
case \(D=2L\) consumes no input.

To check \eqref{eq:step}, any window containing an entire guard fails
by absence. A start in the copy reads into the first \(U\). If it takes
only \(j\le L\) digits there, its start is \(a+j-1\) and a match would
violate the first implication of Lemma~\ref{lem:guards}. A start in
\(V\), with \(j\) digits remaining in \(V\), would read \(P_{N+1-j}\)
in the next copy and violate the second implication. Finally a start in
any \(U z_j\) sees the entire next guard because \(2L+T\le N+1\).
These cases exhaust the possible starts.

This proves all required returns for every input. At any cut \(k\)
the positions carrying input digits directly are independent of the
values read. Reading those positions in order recovers a prefix of \(z\).
The guards themselves may depend on earlier output digits.

\section{The tree of copied prefixes}\label{sec:tree}

For \(k>0\), let \(\tree_k\) have root interval \([0,k)\). Each node
\([a,a+t)\) has children
\[
 [a+\ell_i,a+\ell_i+b_i(t))\qquad(b_i(t)>0).
\]
They are disjoint, are contained in their parent, and omit its initial
point. Lengths decrease strictly along paths. The tree is finite,
all left endpoints are distinct, and the number of nodes is \(Q(k)\le k\).
Set \(\tree_0=\varnothing\).
Call an edge \emph{full} when its child has length \(n_i\). At most
one child of each node is truncated. An edge may be truncated even if
its descendants include full edges.

For the schedule restricted to rows \(i\ge I\), restarting the count at
the root gives \(Q_I(k)\). We have
\begin{equation}\label{eq:tail}
 Q_I(k)\le Q(k)\le\ell_I Q_I(k).
\end{equation}
For the upper bound attach each discarded node to its closest retained
ancestor. The discarded child subtrees at any retained node have at most
\(\sum_{i<I}n_i=S_I\) nodes altogether since each has size at most its
length. Including the retained node gives \(1+S_I\le\ell_I\).
Dropping early rows also changes \(C(k)\) by at most \(S_I\).

\begin{lemma}[Necessity of sparse marks]\label{lem:necess}
If \(x\) is normal and obeys the copy equations for \(i\ge I\), then
\(Q(k)=o(k)\).
\end{lemma}
\begin{proof}
In the restricted tree each node of length \(t\) reads precisely \(P_t\),
by induction down the tree. For \(k\ge m\ge1\), the nodes of length at
least \(m\) thus start at distinct occurrences of \(P_m\) in \(P_k\).
Charge each smaller node to its nearest ancestor of length at least \(m\).
Each such ancestor has at most \(m\) full children shorter than \(m\),
and at most one truncated child. Each short subtree contains fewer than
\(m\) nodes. Thus
\[
 Q_I(k)\le(1+m^2+m)A_{P_m}(P_k).
\]
Dividing by \(k\) and taking the upper limit at fixed \(m\) bounds the
limsup by \((1+m^2+m)B^{-m}\). Now let \(m\to\infty\) and apply
\eqref{eq:tail}.
\end{proof}

\begin{lemma}[Slack in the direct copy count]\label{lem:slack}
If \(\rho<1\), then \(Q(k)=o(k)\).
\end{lemma}
\begin{proof}
Put \(M=\limsup_{k\to\infty}Q(k)/k\le1\). For \(\varepsilon>0\)
choose \(m\) with \(Q(t)\le(M+\varepsilon)t\) for \(t\ge m\).
At the root, children shorter than \(m\) contribute at most \(m^2+m\)
nodes in their subtrees, as above. Therefore
\[
 Q(k)\le1+m^2+m+(M+\varepsilon)C(k).
\]
Taking upper limits after division by \(k\) gives
\(M\le(M+\varepsilon)\rho\). Letting \(\varepsilon\downarrow0\)
forces \(M=0\).
\end{proof}

\subsection{A uniform count of large full edges}

The following estimate controls both the cost of guarding a long gap
and the obstruction from a small gap bound. It does not require that
the tree have small depth.

\begin{lemma}\label{lem:threshold}
For an integer \(R\ge1\), let \(D_R(k)\) count the full edges in
\(\tree_k\) whose child length is at least \(R\). Then
\begin{equation}\label{eq:threshold}
 R D_R(k)+\min(R,k)\le 2k .
\end{equation}
\end{lemma}
\begin{proof}
For a child of type \(i\) with \(\ell_i<R\), its subtree contributes
no such edges. Indeed, any row \(j<i\) has \(n_j\le\ell_i<R\),
and \(j\ge i\) has \(e_j\ge e_i>n_i\), so no qualifying destination
fits in a prefix of length at most \(n_i\).

Use induction on \(k\), with \(k=0\) immediate. Accumulate the
contributions of the children in order. Just before row \(i\) set
\(u=\min(k,\ell_i)\). If \(A\) edges have been counted so far,
maintain \(RA\le g(u)\) where \(g(u)=2u-\min(R,u)\).
This holds initially. A child of length \(b=b_i(k)\) has by induction
\(R D_R(b)\le g(b)\). When the incoming edge does not qualify, use
\(g(u)+g(b)\le g(u+b)\), which follows from subadditivity of
\(\min(R,\cdot)\). If it qualifies and \(u\ge R\), then \(b\ge R\)
and \(g(u)+g(b)+R=g(u+b)\). If it qualifies and \(u<R\), the preceding
observation gives \(D_R(b)=0\), and \(g(u)+R\le g(u+b)\) since \(b\ge R\).
In all cases \(u+b\le\min(k,\ell_{i+1})\) and \(g\) is increasing.
Eventually \(u=k\), proving the estimate.
\end{proof}

For a weight \(w\) on positive lengths denote by
\(\mathcal W_w(k)\) the sum of \(w(b)\) over all full edges of child
length \(b\) in \(\tree_k\). For \(J\ge0\), writing the excess of
\(\floor{\log_2 b}\) over \(J\) as a sum of threshold indicators gives
\begin{equation}\label{eq:width}
 \mathcal W_L(k)\le (J+4)Q(k)+\sum_{r>J}D_{2^r}(k)
 \le (J+4)Q(k)+2k\,2^{-J}.
\end{equation}
Only finitely many threshold counts are nonzero. Holding \(J\) fixed
as \(k\to\infty\), then sending \(J\to\infty\), proves
\(\mathcal W_L(k)=o(k)\) whenever \(Q(k)=o(k)\).

\section{Preserving normality}\label{sec:normal}

\subsection{The total cost of auxiliary digits}

Use the construction of Section~\ref{sec:encode}. In \(P_t\) let
\(a(t)\) be the number of direct input digits and \(H(t)\) the number
of remaining positions outside the destinations, including initialization,
pure filling and guard digits. Thus \(a(t)+H(t)=t-C(t)=f(t)\).
Write \(t_v\) for the length of node \(v\) of \(\tree_k\).
Each child contributes its length once as a child and once as a node,
so cancellation gives
\begin{equation}\label{eq:partition}
 \sum_{v\in\tree_k} f(t_v)=k,\qquad
 \sum_v a(t_v)+\sum_v H(t_v)=k.
\end{equation}
These sums count copies of the auxiliary material as well.

Fix an integer \(q\ge1\). Eventually the first three tests in
\eqref{eq:eligible} hold and \(qL(n_i)\le\floor{n_i/2}\).
In any visible prefix of length \(u\) of such a gap the number of
auxiliary digits is at most
\[
 3L(n_i)+u/q .
\]
Indeed a pure gap then has length less than \(2L(n_i)\).
In the guarded case each completed block of \(U\) and \(T\) input
digits costs \(L\le T/q\). A partial block costs at most \(L\).
The entire final part after all full blocks costs at most \(3L\),
including the case of two consecutive guards at the end.
A visible gap always follows a complete copy. Absorbing the initial
region and finitely many exceptional gaps into a constant \(K_q\)
therefore gives
\[
 H(t)\le K_q+3\sum_{i:\,e_i\le t} L(n_i)+f(t)/q .
\]
On summing over the tree we obtain
\begin{equation}\label{eq:cost}
 D(k):=\sum_v H(t_v)\le K_q Q(k)+3\mathcal W_L(k)+k/q.
\end{equation}
By \eqref{eq:width}, when \(Q(k)=o(k)\) the upper limit of \(D(k)/k\)
is at most \(1/q\) for every \(q\). In particular
\[
 D(k)=o(k),\qquad H(k)=o(k),\qquad a(k)=f(k)-o(k).
\]

\subsection{Counting windows through the cuts}

At a node of length \(t\), remove the child intervals and concatenate
what remains in order. Deleting its \(H(t)\) auxiliary digits now gives
\(z[0,a(t))\). Every node reads a prefix of the output, so the input
word obtained at every node starts at input position zero.
The resulting input words can coincide.

Fix a word \(w\) of length \(r\ge1\), and put
\(Z=\sum_v A_w(z[0,a(t_v)))\). For \(k>0\),
\begin{align}
 A_w(P_k)&\le Z+rD(k)+2(r-1)(Q(k)-1),\label{eq:cutupper}\\
 Z&\le A_w(P_k)+(r-1)D(k)+(r-1)(Q(k)-1).\label{eq:cutlower}
\end{align}
Indeed removing one child and retaining the child separately can lose
at most \(2(r-1)\) crossing windows and create at most \(r-1\) at
the new join. Repeat over the \(Q(k)-1\) edges. Deleting one auxiliary
digit can destroy at most \(r\) windows and create at most \(r-1\).
This gives both inequalities, including when adjacent cuts interact.

For normal \(z\) and each \(\varepsilon>0\), there is a constant \(K\)
such that for all \(u\ge0\)
\[
 \left|A_w(z[0,u))-B^{-r}u\right|\le\varepsilon u+K .
\]
Summing this estimate, using \eqref{eq:partition}, yields
\[
 \left|Z-B^{-r}(k-D(k))\right|\le\varepsilon k+KQ(k).
\]
With sparse marks, division by \(k\) in \eqref{eq:cutupper} and
\eqref{eq:cutlower}, followed by \(\varepsilon\downarrow0\), proves
normality of \(x\). No independence between the nodes was used.

\subsection{A normal input without a measure argument}

For completeness, concatenate all \(B^j\) words of length \(j\) once
in a fixed order, including leading zeros, to form a block \(V_j\) of
length \(jB^j\). For \(j=1,2,\ldots\), append \((j+1)B\) copies of
\(V_j\). For \(j\ge r\), the number of occurrences of a prescribed
length-\(r\) word entirely inside the individual words of one block is
\((j-r+1)B^{j-r}\). At most \((r-1)B^j\) further occurrences cross
their left boundaries, including the join to preceding material.
The discrepancy from \(B^{-r}|V_j|\) per complete block is thus
\(O_r(B^j)\), uniformly in that material. For any accuracy, all sufficiently
late blocks have relative discrepancy smaller than that accuracy and the
earlier ones have fixed total length. At a cut within stage \(j\ge2\)
there remains at most one incomplete block of length at most \(|V_j|\).
The preceding stage alone has length
\(jB\,|V_{j-1}|=(j-1)|V_j|\). Thus the incomplete contribution is
negligible at every cut. This supplies a normal input in each base.

\begin{proof}[Completion of Theorem~\ref{thm:normal}]
The construction with \(s=0\) and a normal input gives \(E_0\ne\varnothing\)
under the sparse condition. The inclusions \(E_0\subseteq E_I\subseteq\ev\)
and the copy equations from \eqref{eq:exact} give the forward implications.
Lemmas~\ref{lem:necess} and \ref{lem:slack} give necessity and the slack
test. To keep \(s\) digits, apply the construction to the tail starting at
\(I\). Sparsity survives by \eqref{eq:tail}. The first enforced range
\(s<m\le n_I\) includes the required \(n_{I-1}<m\le n_I\).
Finally \(n_{I-1}\ge I\) and \(\ell_I\ge I+1\), so \(I=2s\) suffices.
\end{proof}

\section{Tests using only the schedule}\label{sec:tests}

\subsection{Removing long self-overlaps}

There is one mark in any nonempty prefix up to length \(\ell_0\).
Between successive offsets,
\begin{equation}\label{eq:stage}
 Q(k)=Q(\ell_i)+Q(\min(n_i,k-\ell_i))
 \qquad(\ell_i\le k\le\ell_{i+1}).
\end{equation}
Only the term from row \(i\) changes in \eqref{eq:counts}. In particular
\(Q\) is constant on \([e_i,\ell_{i+1}]\).
Repeated subtraction, or induction using \eqref{eq:stage}, gives
\begin{equation}\label{eq:mod}
 Q(k)=\floor{k/\ell_i}Q(\ell_i)+Q(k\bmod\ell_i)
 \qquad(0\le k\le e_i).
\end{equation}
For \(k\ge\ell_i\) the remainder is less than \(\ell_i\) and at most
\(k-\ell_i\), hence strictly less than \(k/2\). For instance,
\(n_0=8,\ell_0=3,\ell_1=14\) gives \(Q(9)=3\) and
\(Q(11)=Q(14)=4\), while \(C(11)=8\).

Since \(Q\) is nondecreasing, \eqref{eq:mod} on the copy and constancy
on the gap imply
\begin{equation}\label{eq:offset}
 \frac{Q(k)}k\le 2\frac{Q(\ell_i)}{\ell_i}
 \quad(\ell_i\le k\le\ell_{i+1}),\qquad
 Q(k)=o(k)\ \Longleftrightarrow\ Q(\ell_i)=o(\ell_i).
\end{equation}
Indeed if \(k\) is in the copy and \(v=\floor{k/\ell_i}\ge1\),
then \(Q(k)\le(v+1)Q(\ell_i)\) and \(k\ge v\ell_i\).

\begin{proof}[Proof of Theorem~\ref{thm:period}]
For arbitrary rows, a lower bound \(Q(k)\ge ck\) for
\(0\le k\le\ell_i\) extends through the copy by \eqref{eq:mod}.
It extends through the gap with \(c\) replaced by \(ce_i/\ell_{i+1}\).
Starting at \(c=1/\ell_0\), induction gives
\[
 \frac{Q(k)}k\ \ge\ \frac1{\ell_0}\prod_{j<i}\frac{e_j}{\ell_{j+1}}
 \qquad (1\le k\le\ell_i).
\]
Taking \(k=\ell_i\) proves necessity.

For \(n_i=m_i\ell_i\) at every row,
\(Q(\ell_{i+1})=Q(e_i)=(1+m_i)Q(\ell_i)\) by \eqref{eq:mod}.
Thus with \(M_i=\prod_{j<i}(1+m_j)\) we have
\[
 Q(\ell_i)=M_i,\qquad
 \prod_{j<i}\frac{e_j}{\ell_{j+1}}=\frac{\ell_0 M_i}{\ell_i}.
\]
Apply \eqref{eq:offset} and Theorem~\ref{thm:normal}.
For divisibility only on a tail, discard the preceding rows,
use \eqref{eq:tail}, and observe that deleting finitely many positive
factors preserves vanishing of the product.
\end{proof}

Because every factor is in \((0,1]\), the cross-multiplied form of
\eqref{eq:prod} is
\[
 \forall b\in\N\ \exists i\in\N\qquad
 b\prod_{j<i}e_j\le\prod_{j<i}\ell_{j+1}.
\]
The sufficiency argument uses the whole-period hypothesis on a tail.

\subsection{A prescribed upper bound on the gaps}

For \(F\) as in Theorem~\ref{thm:cap}, define integers
\begin{equation}\label{eq:scaled}
 A_0=0,\qquad A_{j+1}=2A_j+F(2^{j+1}),\qquad
 \forall b\in\N\ \exists j\in\N\quad b\,2^j\le A_j .
\end{equation}
The last clause is the predicate \code{Envelope.Diverges}.
Indeed \(A_j/2^j=\sum_{r=1}^j F(2^r)/2^r\) by induction. Nonnegativity
makes unboundedness of these partial sums equivalent to
\eqref{eq:series}. The formal theorem uses the integer predicate, so this
short conversion to real series is part of the written proof.

\begin{proof}[Proof of Theorem~\ref{thm:cap}]
For necessity, let a normal stream obey even just the eventual copy
equations of a schedule satisfying the cap. By Lemma~\ref{lem:necess},
\(Q(k)=o(k)\). All positions outside the destinations lie in the
initial segment or in a gap after a full copy. Thus
\(f(t)\le\ell_0+\sum_{e_i\le t}F(n_i)\), and \eqref{eq:partition} gives
\begin{equation}\label{eq:budget}
 k\le\ell_0Q(k)+\mathcal W_F(k).
\end{equation}
Let \(W_j(k)\) count this same weight on full edges with child lengths
strictly less than \(2^j\). Monotonicity and Lemma~\ref{lem:threshold}
imply
\begin{align*}
 W_J(k)&\le F(2^J)Q(k),\\
 W_{r+1}(k)-W_r(k)&\le F(2^{r+1})D_{2^r}(k)
                   \le 2k F(2^{r+1})/2^r.
\end{align*}
For any \(J\), take \(k>0\) so large that
\((\ell_0+F(2^J))Q(k)\le k/2\). Choose \(j\ge J\) with \(2^j>k\),
so \(W_j(k)=\mathcal W_F(k)\). Summation gives
\[
 \frac k2\le W_j(k)-W_J(k)
 \le 4k\left(\frac{A_j}{2^j}-\frac{A_J}{2^J}\right).
\]
Starting at \(J=0\), each such step increases the partial sum by at
least \(1/8\). Iteration gives the last clause of \eqref{eq:scaled}.

For sufficiency take
\[
 n_i=\ell_i=2\cdot 2^i+A_i,\qquad
 \ell_{i+1}=2\ell_i+F(2^{i+1}).
\]
The gap is positive and at most \(F(n_i)\) because \(n_i\ge2^{i+1}\).
This is a strict whole-period schedule. By Theorem~\ref{thm:period},
\[
 Q(\ell_i)=2^i,\qquad
 \frac{Q(\ell_i)}{\ell_i}=\frac1{2+A_i/2^i}\longrightarrow0 .
\]
Equations~\eqref{eq:offset} and Theorem~\ref{thm:normal} give a normal
realization from row zero.
\end{proof}

For example, a fixed bound on the gaps cannot work. More quantitatively,
if \(d_i\le A L(n_i)\) with \(A\in\N\), combine
\(k\le\ell_0Q(k)+A\mathcal W_L(k)\) with \eqref{eq:width} at \(J=4A\)
to obtain
\[
 k\le 2\bigl(\ell_0+A(4A+4)\bigr)Q(k).
\]
Here \(2A/2^{4A}\le1/2\). Restricting to a tail shows that even
eventually logarithmic gaps obstruct a normal stream with eventual copies.

\section{Dimension on the real line}\label{sec:geometry}

For a stream \(x\) denote the integer represented by \(P_k\), including
leading zeros, by \(c_k(x)\). The value of the stream belongs to the
closed cell
\[
 [c_k(x)B^{-k},(c_k(x)+1)B^{-k}].
\]
This follows by summing the largest possible tail. Equal cell indices at
a fixed level mean equal prefixes by unique finite positional notation.
A set of diameter at most \(B^{-k}\) meets the values of streams with
at most three possible cell indices. Indeed the greatest and least such
indices can differ by at most two. This accommodates both representations
of a cell endpoint.

\paragraph{Dimension conventions.}
Passing from \(B^{-k}\) to arbitrary scales does not change the box
limits. For \(B^{-k-1}<\delta\le B^{-k}\), the minimal cover count at
diameter \(\delta\) is between \(N_k\) and \(N_{k+1}\), and
\(-\log_B\delta\) lies between \(k\) and \(k+1\).
In \eqref{eq:pack} allowing a covering union instead of equality is
equivalent by intersecting each piece with \(S\).
The identification with packing dimension defined via packing measure
is the classical modified upper box characterization
\cite[Proposition 3.8]{Falconer}. These convention comparisons are
external to the formal proof. Its definitions are the sampled box limits
and \eqref{eq:pack}, with Mathlib's \code{dimH} for Hausdorff dimension.

\subsection{Two finite coding estimates}

Assume now \(Q(k)=o(k)\) and fix \(I\).
The copy equations for \(i\ge I\) determine any prefix from its digits
outside these destinations. To recover the other digits, go from left to
right and read the earlier source index, even within the same destination.
At most \(f(k)+S_I\le f(k)+\ell_I\) digits need to be specified.
Using the cell cover gives
\begin{equation}\label{eq:uppercode}
 N_k(E_I)\le B^{f(k)+\ell_I}.
\end{equation}
The same estimate holds for every subset.

For the other direction retain a prescribed word of length \(s\)
satisfying \(s\le n_{I-1}\), \(2s\le\ell_I\), allowing \(s=0\).
Let \(X\) be the subset of \(E_I\) defined by this requirement. Apply
the encoder of Section~\ref{sec:encode} to the tail beginning at row \(I\).
By \eqref{eq:tail} and \eqref{eq:cost}, its directly readable length
\(a_I(k)\) satisfies
\begin{equation}\label{eq:lowercode}
 a_I(k)\ge f(k)-o(k).
\end{equation}
In fact removing early rows increases the number of positions outside
destinations, and the auxiliary cost for the tail is \(o(k)\). For any
two inputs whose encoded outputs agree on \(k\) digits, the inputs agree
on \(a_I(k)\) digits. This implication uses the positions of the input
digits alone, so their surrounding guards need not be fixed in advance.

\subsection{A mass bound without measurability assumptions}

Let \(\lambda\) be the product probability of independent uniform input
digits. For a fixed word \(w\) of length \(r\ge1\), split all starts
into residue classes modulo \(r\). In each class the indicators of a match
are independent and identically distributed with mean \(B^{-r}\),
since their digit windows are disjoint. By the strong law of large
numbers their averages converge almost surely to this mean. Each class
has asymptotic proportion \(1/r\), and the last \(r-1\) incomplete starts
do not affect the limit. Intersecting over the countable family of words
gives a full-measure set of normal inputs.

Let \(g(z)\) be the value of the encoded stream and set
\(\nu(S)=\lambda^*(g^{-1}S)\) for arbitrary \(S\subseteq\R\), where
\(\lambda^*\) denotes outer measure. This is a countably subadditive
outer measure with \(\nu(\R)=\nu(X)=1\) by the preceding paragraph
and normality transfer. For a single output prefix, the preimage of the
corresponding digit condition lies in one input cylinder of length
\(a_I(k)\), if nonempty. The three-cell bound therefore gives
\begin{equation}\label{eq:mass}
 \diam V\le B^{-k}\qquad\Longrightarrow\qquad
 \nu(V)\le3 B^{-a_I(k)}
\end{equation}
for arbitrary real sets \(V\). In particular there is no need to prove
measurability of a piece in a countable decomposition or even of the
encoder to apply this bound.

\subsection{Fixed enforcement}

Write \(h=\liminf f(k)/k=1-\rho\) and \(p=\limsup f(k)/k=1-\sigma\).
By \eqref{eq:uppercode}, the two box dimensions of \(E_I\) are at most
\(h,p\), respectively. Equation~\eqref{eq:pack} then gives \(\PD E_I\le p\).
For \(d>h\), choose \(\eta>0\) with \(h+\eta<d\). Infinitely often
\(f(k)/k\le h+\eta\), so the level \(k\) covers have total \(d\)-cost at
most \(B^{\ell_I+(h+\eta-d)k}\) along these levels. This tends to zero
and proves \(\HD E_I\le h\).

For \(0<d<h\), estimate \eqref{eq:lowercode} gives \(a_I(k)\ge(k+1)d\)
for all sufficiently large \(k\). At small positive diameter choose
\(B^{-k-1}<\diam V\le B^{-k}\) to conclude from \eqref{eq:mass} that
\(\nu(V)\le3(\diam V)^d\). At diameter zero take \(k\to\infty\) in
\eqref{eq:mass}. Summing over any sufficiently fine countable cover of
\(X\) gives total \(d\)-cost at least \(1/3\), hence \(\HD X\ge h\).
For \(h=0\) nonnegativity suffices.

If \(Y\) is a subset of the image of the digit map with
\(\nu(Y)>0\), every level \(k\) cover yields
\[
 N_k(Y)\ge \tfrac13\nu(Y)B^{a_I(k)} .
\]
Thus \(\LB Y\ge h\) and \(\UB Y\ge p\). This applies to \(X\). In every
countable decomposition of \(X\), some piece has positive outer measure.
It has upper box dimension at least \(p\), so \(\PD X\ge p\).
Together these bounds prove \(\dims X=\dims E_I=(h,p,h,p)\).

\subsection{Eventual enforcement and localization}

Hausdorff dimension is countably stable, and the decomposition
\(\ev=\bigcup_I E_I\) bounds \(\PD\ev\) by \(p\) directly in
\eqref{eq:pack}. Both bounds hold for subsets by monotonicity.
Every interval \((a,b)\) with \(0\le a<b\le1\) contains an entire
closed cell. For example take \(B^{-s}<(b-a)/2\) and the first cell
whose left endpoint exceeds \(a\). Prescribe its \(s\) digits, starting
enforcement at \(I=2s\). The resulting nonempty set \(X\) lies inside
\(\ev\cap(a,b)\), giving the matching Hausdorff and packing lower bounds.

Every subinterval contains such a solution. Hence the closure of the
local set contains \([a,b]\). Taking closures in a finite cover preserves
its diameter bound and covers the closure of the union. In particular
\(N_k(\ev\cap(a,b))\ge (b-a)B^k\) by interval length, whereas the
ambient interval has a cover by \(B^k\) cells. Both box dimensions are
one, locally and globally. This proves the dimension formulas in
Theorem~\ref{thm:geometry}.

\section{Realizing the whole triangle}\label{sec:spectrum}

We give the real-parameter construction used in the geometry modules.
Let \(0\le h\le p\le1\), \(\rho=1-h\) and \(\sigma=1-p\).
For integers \(D,E\ge0\), set
\[
 G_\sigma(D,E)=D+E+
 \begin{cases}
 D^2,&\sigma=0,\\
 \ceil{(1-\sigma)D/\sigma},&\sigma>0 .
 \end{cases}
\]
The last summand is nondecreasing in \(D\). As \(D\to\infty\) with
\(E/D\to0\),
\begin{equation}\label{eq:spread}
 D/G_\sigma(D,E)\longrightarrow\sigma.
\end{equation}
For \(\sigma=0\) use \(D/G_\sigma(D,E)\le1/D\) for \(D>0\).
Otherwise divide the denominator by \(D\) and use the ceiling error
of less than one.

\paragraph{Positive Hausdorff dimension.}
Suppose \(h>0\), and put \(\alpha=(p-h)/h\ge0\). From \(S_0=0\) define
\begin{equation}\label{eq:positive}
 \ell_i=G_\sigma(S_i,i+1),\qquad
 n_i=i+1+\ceil{\alpha\ell_i},\qquad S_{i+1}=S_i+n_i .
\end{equation}
Monotonicity of the last summand of \(G_\sigma\) yields
\(\ell_{i+1}\ge\ell_i+n_i+1\). Thus \(n_i\) is strictly increasing,
including when \(\alpha=0\).
Since \(S_i\ge i(i+1)/2\), equation~\eqref{eq:spread} gives
\(S_i/\ell_i\to\sigma\) and \((i+1)/\ell_i\to0\).
Consequently \(n_i/\ell_i\to\alpha\) and
\[
 \frac{S_{i+1}}{e_i}
 =\frac{S_i/\ell_i+n_i/\ell_i}{1+n_i/\ell_i}
 \longrightarrow \frac{\sigma+\alpha}{1+\alpha}=1-h .
\]
Sparsity follows from Lemma~\ref{lem:slack}. This includes \(p=1\)
and the vertex \(h=p=1\).

\paragraph{Zero Hausdorff dimension.}
For \(h=0\), start at \(\ell_0=1\) and set
\begin{equation}\label{eq:edge}
 n_i=(i+1)\ell_i,\qquad e_i=(i+2)\ell_i,\qquad
 \ell_{i+1}=G_\sigma(e_i,\ell_i).
\end{equation}
Then \(\ell_{i+1}\ge(i+3)\ell_i\), so the schedule is strict.
We have \(1\ge S_{i+1}/e_i\ge(i+1)/(i+2)\), giving peak limit one.
By \eqref{eq:spread}, \(e_i/\ell_{i+1}\to\sigma\), so
\(S_{i+1}/\ell_{i+1}\to\sigma\) as required. The whole-period step
gives
\[
 \frac{Q(\ell_{i+1})}{\ell_{i+1}}
 \le\frac{i+2}{i+3}\frac{Q(\ell_i)}{\ell_i},
 \qquad
 \frac{Q(\ell_i)}{\ell_i}\le\frac{2}{i+2}.
\]
Thus \eqref{eq:offset} proves sparsity even at \(p=0\) and \(p=1\).

Together with Section~\ref{sec:geometry} these schedules prove attainability
in Theorem~\ref{thm:geometry}. Conversely a nonempty \(E_I\) forces
sparsity, and the lower and upper limits of \(f(k)/k\) lie in \([0,1]\)
in that order. This completes the proof.

\begin{example}[The same copy densities can have opposite outcomes]
Keep \(\ell_0=1\), \(n_i=(i+1)\ell_i\) but take
\(\ell_{i+1}=e_i+1\). Both endpoint ratios of the direct copy count
tend to one, by the same peak estimate and \(e_i/\ell_{i+1}\to1\).
The gap bound now rules out even eventual normal copies.
In contrast \eqref{eq:edge} at \(h=p=0\) has these same two limits
and admits normal exact returns.
\end{example}

\begin{cor}[Grouped square shifts]\label{cor:square}
Prescribe any \(s\ge0\) initial digits in base \(B\), and let \(g\ge1\)
be an integer. For every \(i\ge0\) require
\[
 s+ig<m\le s+(i+1)g
 \quad\Longrightarrow\quad R_m=(s+(i+1)g)^2 .
\]
The set of normal values is nonempty and all four dimensions are
\(1-1/(2g)\). Lengths \(m\le s\) have no additional requirements.
\end{cor}
\begin{proof}
Use \(n_i=s+(i+1)g\), \(\ell_i=n_i^2\). Then
\(d_i=(2g-1)n_i+g^2>0\), \(s\le n_0\), and \(2s\le\ell_0\).
Since \(S_i=is+gi(i+1)/2\), both endpoint ratios converge to \(1/(2g)\).
Use the seeded first row of Section~\ref{sec:encode} and the sparse
condition from Lemma~\ref{lem:slack}. The proof in
Section~\ref{sec:geometry} applies directly. For the upper estimate the
required equations already imply all copies, including the full first
one since \(n_0>s\). For the lower estimate the seeded encoder retains
the first \(s\) digits and enforces exactly the required ranges.
\end{proof}

The example at the beginning takes \(s=6\) and \(g=2\).
For a separate rational illustration, \code{spectrum.py} uses the
recurrence represented in \code{Proofs.RationalSpectrum}. At
\((h,p)=(1/3,3/4)\) it takes
\(\ell_i=i+1+4S_i,\ n_i=i+1+5S_i\). The first three pairs
\((n_i,\ell_i)\) are \((1,1),(7,6),(43,35)\).
The third start and end ratios are \(8/35\) and \(51/78\).
The limiting ratios \(1/4\) and \(2/3\) follow by dividing by \(S_i\).
This example uses a different schedule from \eqref{eq:positive}.
The shared endpoint limits are what determine the dimensions.

\appendix
\section{A marker in the proof of Peng's Lemma 2}\label{app:peng}

This appendix concerns the insertion rule on page 132 of \cite{Peng}.
We use \emph{one-based positions} here, with both endpoints of an indexed
word included. Write \(\widehat R_v=R'_v+1\), the least start \(j>v\)
of another copy of the first \(v\) letters. The lemma on page 131
requires its equalities for all groups from \emph{some} index onward.

\paragraph{Parameters and rule.}
Use the alphabet \(\{1,2\}\), the transposition \(\gamma\) of its
letters, \(k_i=i+3\) for \(i\ge2\), and \(l_i=(i+2)^3\) for \(i\ge1\).
Then \(l_{i+1}-l_i\ge k_{i+1}+3\), \(l_i\ge k_{i+1}+1\), and
\(\sum_{j=1}^i k_{j+1}=i(i+9)/2=o(l_i)\).
For the first two checks the seed consists of \(q\) copies of \(2\) followed entirely by ones.
It belongs to Peng's \(E_q\), since the required positions
\(kq+1\) and \(kq+q\) for \(k\ge1\) are ones.
We follow the English proof on p.~132, which permits \(q=3\).
Both \(q=3\) and \(q=5\) satisfy \((q-2)/q>1-\delta\) with
\(\delta=3/4\), and the least \(n\ge2\) with \(k_{n+1}>q\) is \(n_0=2\).

At step \(n\), keep the first \(l_n-2\) letters of the old sequence,
then insert a \(1\), the first \(k_{n+1}-1=n+3\) old letters, the letter
\(\gamma(x^n_{k_{n+1}})\), and a \(1\), followed by the old suffix
starting at \(l_n-1\). The copy starts at \(l_n\).
All later insertions preserve the entire inserted block because the next
cut keeps at least \(l_n+k_{n+1}+1\) letters. This also preserves
the earlier starts tested below.

\paragraph{An interior marker.}
The proof confines occurrences of \(q\) successive maximal letters to
the beginning and the designated copy starts. For \(q=3\), the first
insertion places \(222\) at positions \(64\) through \(66\). At step
\(63\) the copy length is \(66\), so it copies this occurrence to
\[
 l_{63}+64-1=274688,\qquad
 l_{63}=274625<274688<287496=l_{64}.
\]
This is an additional start. The general mechanism is that a word of
length \(q\) at positive zero-based offset \(s\) reappears at \(a+s\)
whenever a copy of length \(L\ge s+q\) is placed at offset \(a\).
If \(a+L\le b\), that start is strictly between \(a\) and \(b\).
Thus sufficiently long copies keep producing interior markers.

A short marker alone cannot certify an early return for the next group.
In the \(q=3\) example a finite scan finds common-prefix lengths \(3\)
and \(63\) at positions \(274688\) and \(274689\), respectively.
Both are below \(67\). The same scan finds
\(\widehat R_{66}=274625\) and \(\widehat R_{67}=287496\).
These numerical checks are reproducible with \code{literature_check.py}.
The explicit copied occurrence already disproves the assertion about
all marker positions without relying on a search.

\paragraph{An early equality in the same construction.}
With \(q=5\), the first six letters are \(222221\). Step 2 places
\(2222221\) at positions \(64\) through \(70\), as the flipped sixth
letter is \(2\). Starts \(7\) through \(63\) begin with \(1\), start \(64\)
fails at the sixth letter, and start \(65\) matches. Thus
\(\widehat R_6=65\ne125=l_3\).
This is a failure of the proof's stronger assertion of equality
throughout the construction from \(n_0\). One such early failure suffices here.
It gives no contradiction to the eventual quantifier or to the
full-dimension conclusion of Lemma 2, and no refutation of Peng's main
theorem.

\paragraph{How many seed digits can be read back?}
A separate estimate on p.~132 of \cite{Peng} subtracts insertions
through \(t-1\) for \(l_t\le k<l_{t+1}\). Write \(b_i=k_{i+1}+2\).
Row \(i\) occupies \([l_i-1,l_i+k_{i+1}]\) in one-based positions.
These intervals are disjoint and later operations preserve earlier
blocks. The number of seed letters retained in order after deleting
their intersections with \([1,k]\) is
\[
 k-\sum_{i=n_0}^{t-1} b_i-\min\{b_t,k-l_t+2\}
    -\mathbf{1}_{\{k=l_{t+1}-1\}} .
\]
The last term accounts for the leading \(1\) of the next insertion.
The cumulative hypothesis still makes the total loss \(o(k)\).

The following pair of seeds shows why we must subtract
\(\min\{b_t,k-l_t+2\}\) for the current row. Keep \(q=5\)
and the parameters above. For large \(t\equiv2\pmod5\), let
\(k=l_t\), \(S=\sum_{i=2}^{t-1}(i+6)\), and \(j=k-S\).
Then \(S\equiv0\pmod5\) by grouping five consecutive terms and
\(j\equiv4\pmod5\), a free seed position. Change just this letter
of the all-ones tail to \(2\) in a second seed. Since
\(l_t-l_{t-1}\sim3t^2\) and \(S\sim t^2/2\), we have \(j>l_{t-1}\)
and \(j>t+4\) for all sufficiently large such \(t\).
Rows \(2,\ldots,t-1\) insert identical blocks before the difference
and move it to \(k\). Row \(t\) inserts another identical block
starting at \(k-1\), moving the difference beyond \(k\).
Thus the outputs agree through \(k\), while the inputs differ at
\(k-S\). This affects the proposed finite readback bound.
The corrected loss above suffices for the asymptotic estimate.
See \code{checks/readback.py} for finite checks.

\paragraph{Independent consistency check.}
Under the hypotheses of Peng's lemma the shifted schedule of
Section~\ref{sec:prior} is strict after any needed initial reindexing and
has \(\rho=0\). Theorems~\ref{thm:normal} and \ref{thm:geometry} therefore
give a set of normal values of Hausdorff dimension one. The positive-shift
return equals the non-overlap return in each prescribed group because
\(\ell_j\ge n_j\). The value map from the symbolic space is Lipschitz
by the cell bound, so the corresponding symbolic set has dimension at
least one. The full shift has dimension at most one by its \(B^k\)
cylinders of diameter \(B^{-k}\). This recovers the eventual
full-dimension conclusion by a separate argument. The translation,
the attribution and the two numerical examples are written checks.
The module \code{Proofs.Nested} proves general copying and mismatch
facts and an independent compatibility example.

\section{When destinations touch}\label{app:touch}

Return to zero-based indexing. In this appendix alone replace \(d_i\ge1\)
in \eqref{eq:strict} by \(d_i\ge0\), retaining the positive initial
length and offset and the strictly increasing lengths. We address
firstness without a frequency requirement.

For a position \(t\), repeatedly replace \(t=\ell_i+j\) in a destination
by \(j\), until reaching a position outside the destinations.
Denote the result by \(o(t)\). Each step decreases the position, and
the destination intervals are disjoint. In any stream obeying the copies
one has \(x_t=x_{o(t)}\).

\begin{prop}\label{prop:touch}
For \(B\ge3\), a stream realizing all prescribed first returns exists
if and only if
\[
 d_i=0\quad\Longrightarrow\quad o(n_i)\ne0
 \qquad\text{for every }i .
\]
\end{prop}
\begin{proof}
When \(d_i=0\) there are two consecutive copies of \(P_N\), \(N=n_i\),
where the second uses only the start of the next destination.
Every length-\((N+1)\) window beginning in the first copy has equal
first and last symbols. Thus \eqref{eq:step} holds if \(x_N\ne x_0\).
If \(x_N=x_0\), the window starting at \(\ell_i\) matches \(P_{N+1}\),
contradicting the required later return. This proves necessity.

For sufficiency use \(x_0=0\), put \(1\) at the other initial positions,
and copy as usual. In each positive gap write \(2\) if \(x_N=1\), and
\(1\) otherwise. All free positions except zero are nonzero, whence
\(x_t=0\) exactly when \(o(t)=0\). The preceding test handles touching,
and Lemma~\ref{lem:pure} handles the positive gaps.
\end{proof}

For a binary obstruction, prescribe \(R_1=2,\ R_2=R_3=4,\ R_4=7\).
Then \(x_1\ne x_0\) and \(x_2=x_0\). Excluding a length-two match at
shift two gives \(x_3\ne x_1\), hence \(x_3=x_0\) in a binary alphabet.
The copy at four and \(x_7=x_0\) now give a length-four match at four,
a contradiction. Even independent of alphabet size, the first two rows
\((n_i,\ell_i)=(1,1),(2,2)\) force \(x_0=x_1=x_2\), making \(R_2=2\)
impossible.

The formal compactness test for normal exact solutions with touching
uses an additional common frequency threshold for every word and
accuracy across all finite witnesses. This quantified condition gives no
general sufficiency of sparse marks with touching. We draw no extension
of the normality or dimension formulas to this setting.

\section{Reading the formal statements}\label{app:formal}

The accompanying \href{https://github.com/wdlpiaoyi/PrefixReturns/blob/v0.1.0/THEOREMS.md}{\code{THEOREMS.md}} maps assertions to source declarations.
The combinatorial development uses natural-number inequalities.
For example, if \(c(k)=A_w(P_k)\) and \(q=B^{|w|}\), the two inequalities
in \code{freqBound} for a positive integer \(t\) amount to
\(t|q c(k)-k|\le k\). Requiring them eventually for each such \(t\)
gives the usual frequency limit. Similarly \code{Density.Sparse} means
\(\forall b\in\N\ \exists K\ \forall k\ge K,\ bQ(k)\le k\).
The geometry development uses real limits and the dimensions specified
in Section~\ref{sec:results}.

Lean checks the formal statements relative to their definitions and
dependencies. The prose, including the return-convention comparison
and Appendix~\ref{app:peng}'s readback correction, and the Python
implementations require separate review. In particular, \code{radix.py}
selects the first eligible guards in lexicographic order and uses its own
switching thresholds. Lean chooses witnesses without prescribing their order.
\paragraph{Provenance and AI contributions.}
The human contributor wdlpiaoyi posed the original question, initiated and
maintained the project, organized the research, supplied computing resources
and directed its release. OpenAI's GPT-6.3 Astra, used through Codex,
led the mathematical exploration, theorem discovery, proof writing, Lean
formalization, finite experiments, literature searches, comparison with
earlier sources and manuscript drafting. Fresh Astra sessions independently
reviewed the combinatorial proofs, geometry, formal scope and literature,
and another checked the Chinese companion. A Gemini Carbon consultation
concerned a separate follow-up problem and is outside these results.
ChatGPT Dot prepared the submission draft and incorporated editorial
suggestions from Gemini Carbon High. A separate Codex session compared
the draft with the release and edited the exposition and references.
The contributor does not claim to have independently derived or
expert-reviewed the proofs. No independent human mathematical peer review
has occurred.

The frozen source, formalization, bilingual manuscripts, verification
transcript and review history are available in the
\href{https://github.com/wdlpiaoyi/PrefixReturns/releases/tag/v0.1.0}{public
PrefixReturns v0.1.0 release}. See
\href{https://github.com/wdlpiaoyi/PrefixReturns/blob/v0.1.0/CREDITS.md}{the contribution statement}
and \href{https://github.com/wdlpiaoyi/PrefixReturns/blob/v0.1.0/REPRODUCE.md}{the reproduction guide}.
The project code is MIT licensed. This preprint adapts the
\href{https://github.com/wdlpiaoyi/PrefixReturns/tree/v0.1.0}{anonymous
English manuscript by the PrefixReturns Project (wdlpiaoyi)} under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
It clarifies the opening example and Appendix~\ref{app:peng}, updates
the references and adds the comparison with Reda~\cite{Reda} and this
disclosure. The mathematical statements and arguments are unchanged.

\end{document}